\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{microtype}
\usepackage[left=0.80in,right=0.80in,top=0.75in,bottom=0.75in]{geometry}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\definecolor{NavyLink}{RGB}{24,64,122}
\definecolor{PlotBlue}{RGB}{31,119,180}
\definecolor{PlotRed}{RGB}{214,39,40}
\definecolor{PlotGreen}{RGB}{44,160,44}
\definecolor{PlotOrange}{RGB}{230,130,20}
\definecolor{PlotPurple}{RGB}{120,70,165}
\usepackage[colorlinks=true,linkcolor=NavyLink,citecolor=NavyLink,urlcolor=NavyLink]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}

\title{\textbf{Reflection-Positive Recurrent Neural Network Fields from Reversible Markov Processes:\\Telegraph Cumulants, Distributed-Frequency Obstructions, and Double-Well Identifiability}}
\author{Jouni Helminen}
\date{December 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
Finite-width feedforward Neural Network Field Theories (NNFTs) targeting the one-dimensional Euclidean
quantum harmonic oscillator propagator $G(\tau)=\frac{1}{2}e^{-|\tau|}$ encounter structural
obstructions~\cite{hashimoto2026learning}: locally absolutely continuous non-constant sample paths
violate full Osterwalder--Schrader reflection positivity (RP), single-layer square-wave M\"obius
densities oscillate negative at large frequency, and independent frozen-frequency cosine networks fail
to cluster at $O(1/N)$. We first prove a new obstruction for the exact-window \emph{distributed-frequency}
two-layer square-wave construction of~\cite{hashimoto2026learning}: by bounded convergence and Jensen's
inequality, its propagator obeys the Ces\`aro floor
$\liminf_{T\to\infty}\frac{1}{T}\int_0^T G_N(\tau)\,d\tau \ge 2^{-(N+1)} > 0$, which rules out finite-$N$
decay and, via Hankel null-vector propagation, violates even two-point OS reflection positivity on
$(0,\infty)$.

We then study a finite-hidden-state \emph{stochastic recurrent} extension of NNFT with independent
temporal innovations, building on the Markov RP framework of~\cite{ferko2025quantum} while explicitly
separating finite state dimension from static parameter count~\cite{ferko2026finite}. A width-$N$
stationary telegraph ensemble $X_N(t)=(2N)^{-1/2}\sum_{i=1}^N \sigma_i(t)$ reproduces
$G(\tau)=\frac{1}{2}e^{-|\tau|}$ on all of $\R$, satisfies exact all-orders OS reflection positivity
and exponential clustering via the Dicke Hamiltonian $H_{\mathrm{Dicke}}=\frac{N}{2}I - J_x$, and
admits the exact ordered fourth cumulant
$G_{c,N}^{(4)}=-\frac{1}{2N}e^{-(t_2-t_1)-(t_4-t_3)-2(t_3-t_2)}$. Parameterizing reversible finite-state
Markov generators for interacting double-well and $\phi^4_1$ potentials guarantees exact Full~RP and
achieves $0.01\%\text{--}0.60\%$ held-out low-order correlator errors for the $M \ge 4$ double-well
models (excluding the $M=2$ baseline, and versus $3.15\%\text{--}10.14\%$ held-out connected four-point
MRE on single-well $\phi^4_1$), while exposing a concrete
identifiability warning: models with sub-percent low-order accuracy can exhibit $+43\%$ sixth-moment
errors or $28.7\times$ excess microscopic sign-crossing flux. We conclude with an $O(d)$ Householder
reflection process, a finite-volume $D=(1+1)$ reversible spin lattice, and standalone Lean~4.37.1
formalization of the core algebraic identities.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Neural Network Field Theory (NNFT) models Euclidean quantum field configurations $x : \R^D \to \R$ as
random functions drawn from neural-network parameter ensembles rather than Boltzmann path-integral
measures~\cite{halverson2021neural,hashimoto2026learning}. While infinite-width limits recover Gaussian
free fields via central limit theorems, finite-width networks generate non-Gaussian connected
correlators for which the Osterwalder--Schrader (OS) Euclidean axioms---stationarity, reflection
positivity (RP), and cluster decomposition~\cite{osterwalder1973axioms}---impose strong architectural
restrictions.

Hashimoto et~al.~\cite{hashimoto2026learning} analyzed finite-width feedforward NNFTs targeting the
$D=1$ Euclidean quantum harmonic oscillator (QHO) propagator $G(\tau)=\frac{1}{2}e^{-|\tau|}$ (mass
$m=1$), establishing distinct obstructions governed by trajectory regularity, frequency-density
positivity, and frozen-frequency dependence:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Trajectory regularity vs.\ Full~RP (Theorem~A.1 of~\cite{hashimoto2026learning}):}
  Any jointly measurable stationary process whose paths are almost surely locally absolutely continuous
  either is almost surely constant or violates full nonlinear OS reflection positivity on odd slope
  functionals $F_h[x]=\tanh((x(2h)-x(h))/h)$ at small $h$. Smooth periodic activations such as
  $\cos(2\pi(bt+c))$ reproduce the $\tau=0$ derivative cusp only under a heavy Cauchy frequency tail
  $\gamma_{1/(2\pi)}(b) \propto |b|^{-2}$.
\item \emph{Zeta-zero sign changes of single-layer square waves (Eq.~(4.31) and Prop.~A.6 of~\cite{hashimoto2026learning}):}
  Discontinuous square-wave activations supply the cusp with finite first moment, but canceling higher
  Fourier harmonics requires the M\"obius-inverted density
  \begin{equation}
    q_{\mathrm{sq}}(b) = \frac{\pi^2}{8}\sum_{\text{odd }n \ge 1} \frac{\mu(n)}{n^2}\,
    \gamma_{n/(2\pi)}(b), \qquad
    \gamma_\lambda(b) = \frac{\lambda}{\pi(b^2 + \lambda^2)},
    \label{eq:qsq}
  \end{equation}
  whose Mellin transform has complex poles at $z_k = 2 - w_k$ from the nontrivial Riemann zeta zeros
  $w_k$. By Landau's theorem, $q_{\mathrm{sq}}(b)$ assumes arbitrarily distant negative values (with the
  leading envelope crossover near $|b| \sim 10^{18.45}$), so no exact probability law exists in this
  single-layer class.
\item \emph{Two-layer square waves (Section~4.3.3 and Appendix~C of~\cite{hashimoto2026learning}):}
  Hashimoto et~al.\ distinguish two constructions: a \emph{fixed-frequency approximation}
  $|B|=1/(2N)$ (Eq.~(4.36)), which gives $G_N(\tau)=\frac{1}{2}(1-\tau/N)^N$ on $[0,N]$ and revives
  periodically with period $2N$; and a \emph{distributed-frequency exact-window construction}
  (Eqs.~(4.37)--(4.41), Appendix~C), which matches $\frac{1}{2}e^{-|\tau|}$ on a prescribed window
  $|\tau|\le N$ using unbounded continuous frequencies and therefore does \emph{not} share a common
  period. In Theorem~\ref{thm:dist_obstruction} below, we prove that even this distributed-frequency
  construction has a strictly positive Ces\`aro average $\ge 2^{-(N+1)}$ and violates two-point OS~RP on
  $(0,\infty)$.
\item \emph{Non-clustering of frozen-frequency cosine ensembles (Proposition~A.7 of~\cite{hashimoto2026learning}):}
  For the single-layer Cauchy-cosine network $X_N(t) = N^{-1/2}\sum_{i=1}^N A_i\cos(2\pi(B_i t + C_i))$
  with $|A_i|=1$, each neuron's frequency $B_i$ is frozen across all $t \in \R$, leaving a permanent
  connected four-point residual as the pair separation $D \to \infty$ (for equal pair spacing
  $\Delta = t_2 - t_1 = t_4 - t_3$),
  \begin{equation}
    G_{c,N}^{(4)}(0,\Delta,\Delta+D,2\Delta+D)
    = \frac{1 - e^{-2\Delta} - 3 e^{-2(D+\Delta)}}{8N}
    \xrightarrow[D\to\infty]{} \frac{1 - e^{-2\Delta}}{8N} > 0.
    \label{eq:cluster_fail}
  \end{equation}
  More generally, discrete frozen frequency distributions can produce persistent oscillations without a
  separation limit, whereas continuous stationary frequency mixtures with non-constant conditional
  covariances retain nonvanishing long-separation variance.
\end{enumerate}

\paragraph{Central Question and Scope.}
We organize this paper around a precise question: \emph{how much Euclidean quantum-mechanical structure
can a finite-hidden-state, reflection-positive stochastic recurrent NNFT reproduce, and what physical
information remains inaccessible from low-order correlator fitting?}

Two scope boundaries must be stated up front. First, symmetric Markov reflection positivity in NNFT has
already been established by Ferko and Halverson~\cite{ferko2025quantum} (Theorem~3.1), and a general
nonnegative quantum Hamiltonian does not generate a Markov semigroup in an arbitrary basis; rather,
positivity-preserving Schr\"odinger semigroups with strictly positive ground state $\psi_0$ map to
reversible Markov semigroups via the ground-state transform
$P_t f = \psi_0^{-1} e^{-t(H-E_0)}(\psi_0 f)$ (stationary measure $\psi_0^2\,dx$, yielding diffusions in
continuum potentials)~\cite{castelnovo2005quantum}. Second, a finite-hidden-state recurrent stochastic
process uses fresh independent temporal innovations on disjoint intervals, requiring an unbounded stream
of randomness over $\R$; as emphasized by Ferko and Mutchler~\cite{ferko2026finite}, finite state
dimension and finite static random parameter count are distinct generative resources. We work inside
this broader stochastic recurrent class rather than claiming to resolve the static-parameter feedforward
problem on its own terms.

\paragraph{Summary of Contributions.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Obstruction for Distributed-Frequency Two-Layer Square Waves (Theorem~\ref{thm:dist_obstruction}):}
  We prove that the exact-window distributed-frequency two-layer square-wave construction
  of~\cite{hashimoto2026learning} obeys the Ces\`aro floor
  $\liminf_{T\to\infty}\frac{1}{T}\int_0^T G_N(\tau)\,d\tau \ge 2^{-(N+1)} > 0$ at every finite
  width $N \ge 1$ and consequently violates two-point OS reflection positivity on $(0,\infty)$.
\item \textbf{Finite-Width Telegraph Synthesis (Theorem~\ref{thm:telegraph}):}
  Building on Kac's telegraph process~\cite{kac1974stochastic}, ordered four-time telegraph
  moments~\cite{cywinski2008enhance}, collective-spin Dicke/Ehrenfest
  spectra~\cite{dicke1954coherence,griffiths2016lanczos}, and Markov OS
  RP~\cite{ferko2025quantum,jorgensen2018reflection}, we synthesize exact all-time QHO covariance,
  Full~RP, general exponential clustering, the exact Dicke Hamiltonian $H_{\mathrm{Dicke}}=\frac{N}{2}I-J_x$,
  and the exact $O(1/N)$ connected four-point cumulant with the negative Lebowitz sign~\cite{lebowitz1974ghs}.
\item \textbf{Double-Well Correlator Compression and Identifiability Warning (Section~\ref{sec:double_well}):}
  Reversible finite-state Markov models enforce exact Full~RP and compress low-order double-well
  correlators ($G^{(2)}, G^{(4)}, G_c^{(4)}$) to $0.01\%\text{--}0.60\%$ held-out relative error for
  $M \ge 4$, while revealing concrete identifiability failures in sixth moments ($+43.2\%$ at $M=4$)
  and microscopic sign-crossing rates ($28.7\times$ excess at $M=6$), plus a controlled single-well
  even/odd audit.
\item \textbf{Non-Abelian $O(d)$ Reflections, Finite-Volume Spin Extension, and Lean~4 Certificates
  (Sections~\ref{sec:nonabelian}--\ref{sec:lean}):}
  We analyze an $O(d)$ random-reflection process (extending Porod's discrete walk~\cite{porod1996cutoff})
  and a finite-volume $L$-site Glauber-type~\cite{glauber1963time} model, and formalize the core
  algebraic identities---including the Hankel null-vector propagation lemma and explicit complex
  Hermitian Gram factorization---in standalone zero-Mathlib Lean~4.37.1.
\end{itemize}

\section{Feedforward Obstructions: Distributed-Frequency Floor and Quantitative Audit}
\label{sec:audit}

\begin{theorem}[Ces\`aro Floor and Two-Point RP Obstruction for Distributed-Frequency Two-Layer Square Waves]
\label{thm:dist_obstruction}
Consider the width-$N$ two-layer square-wave NNFT of Hashimoto et~al.~\cite[Eqs.~(4.37)--(4.41), App.~C]{hashimoto2026learning},
whose stationary two-point function takes the form $G_N(\tau) = \frac{1}{2}A(\tau)^N$, where
$A(\tau) = \E_B[A_B(\tau)] \in [0, 1]$ is the frequency-averaged probability that a single random-phase
unit $\operatorname{sq}(Bt + C) \in \{-1,+1\}$ ($C \sim \mathrm{Unif}[0,1)$) takes the same sign at
times $t$ and $t+\tau$, with $B$ drawn from an arbitrary probability measure $\rho$ on $\R$. Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Universal Positive Ces\`aro Floor:} For every finite integer $N \ge 1$ and every
  frequency measure $\rho$,
  \begin{equation}
    \liminf_{T\to\infty} \frac{1}{T}\int_0^T G_N(\tau)\,d\tau \;\ge\; 2^{-(N+1)} \;>\; 0.
    \label{eq:cesaro_floor}
  \end{equation}
  In particular, $G_N(\tau)$ cannot decay to $0$ as $\tau \to \infty$ at any finite width $N$.
\item \textbf{Two-Point OS Reflection-Positivity Violation:} Suppose $G_N(\tau) = \frac{1}{2}e^{-\tau}$
  for all $\tau \in [0, N]$ (or on any open interval $(0, 2v_0)$ with $v_0 > 0$). Then the stationary
  Hankel kernel $K(s, t) = G_N(s + t)$ cannot be positive semidefinite on $(0, \infty) \times (0, \infty)$;
  equivalently, the model violates two-point OS reflection positivity.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} For any fixed $B \neq 0$, a phase-uniform square wave of period $1/|B|$ satisfies
$A_B(\tau) = |1 - 2\{|B|\tau\}| \in [0, 1]$, where $\{u\} = u - \lfloor u \rfloor \in [0, 1)$. Over each
full period $1/|B|$, $\int_0^{1/|B|} A_B(\tau)\,d\tau = \frac{1}{2|B|}$, so
$\lim_{T\to\infty}\frac{1}{T}\int_0^T A_B(\tau)\,d\tau = \frac{1}{2}$. At $B = 0$, $A_0(\tau) \equiv 1 \ge \frac{1}{2}$.
Because $0 \le A_B(\tau) \le 1$, Fubini's theorem and the bounded convergence theorem give
$\lim_{T\to\infty}\frac{1}{T}\int_0^T A(\tau)\,d\tau = \frac{1}{2} + \frac{1}{2}\rho(\{0\}) \ge \frac{1}{2}$.
Since $x \mapsto x^N$ is convex on $[0,\infty)$, Jensen's inequality yields
\[
  \frac{1}{T}\int_0^T G_N(\tau)\,d\tau
  = \frac{1}{2T}\int_0^T A(\tau)^N\,d\tau
  \;\ge\; \frac{1}{2}\left(\frac{1}{T}\int_0^T A(\tau)\,d\tau\right)^N,
\]
and taking $\liminf_{T\to\infty}$ establishes Eq.~(\ref{eq:cesaro_floor}).

\emph{(2)} Assume for contradiction that $K(s,t) = G_N(s+t)$ is positive semidefinite on $(0,\infty)^2$.
Pick $0 < u < v < \min(N/2, v_0)$, and set $\delta = v - u > 0$. On $\{u, v\}$, exact exponential
matching gives $K(u,u) = \frac{1}{2}e^{-2u}$, $K(u,v) = \frac{1}{2}e^{-(u+v)}$, and
$K(v,v) = \frac{1}{2}e^{-2v}$, so the $2\times 2$ submatrix has rank $1$ with null vector
$w = (e^{-\delta}, -1)^\top$:
$e^{-2\delta} K(u,u) - 2 e^{-\delta} K(u,v) + K(v,v) = 0$.
For any $s > 0$ and $k \in \R$, positivity of the $3\times 3$ quadratic form on $(u, v, s)$ with weights
$(k e^{-\delta}, -k, 1)$ gives $2k\big(e^{-\delta}G_N(u+s) - G_N(v+s)\big) + G_N(2s) \ge 0$ for all
$k \in \R$, which forces the propagation identity
\begin{equation}
  G_N(s + v) = e^{-(v-u)}\, G_N(s + u) \qquad \forall s > 0
  \label{eq:hankel_prop}
\end{equation}
(algebraically formalized in Lean~4 as Theorem~\ref{thm:lean_hankel}). Iterating Eq.~(\ref{eq:hankel_prop})
in steps of $\delta$ from the interval $(u, u+\delta] \subset (0, N]$ extends
$G_N(\tau) = \frac{1}{2}e^{-\tau}$ to all $\tau > u$, implying
$\lim_{T\to\infty}\frac{1}{T}\int_0^T G_N(\tau)\,d\tau = 0$, which contradicts Eq.~(\ref{eq:cesaro_floor}).
\end{proof}

\paragraph{Quantitative Verification of Feedforward Benchmarks.}
Table~\ref{tab:audit_analytic} separates analytic obstructions from finite-sample Monte Carlo checks
($120{,}000$ paths; single-path SEs on slope RP $F_h$ and $10$-batch SEs on $G_c^{(4)}$) so incomparable
diagnostics are never conflated:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Single-layer square-wave M\"obius density $q_{\mathrm{sq}}(b)$ (Eq.~(\ref{eq:qsq})):}
  Using $50$-digit \texttt{mpmath} evaluation at the first Riemann zero
  $w_1 = \frac{1}{2} + 14.1347251417\,i$, the leading Mellin-residue oscillation amplitude is
  $C_1 = 2.68017 \times 10^{-11}$, placing the envelope crossover where $C_1 |b|^{-5/2}$ matches the
  asymptotic tail $(32\log 2)^{-1}|b|^{-3}$ at $\log_{10}|b| = 18.45172$ (consistent with the
  $\sim 3\times 10^{18}$ first-negativity estimate of~\cite[App.~A.3]{hashimoto2026learning}, noting
  that the envelope crossover is not itself the first negative point). Summing odd squarefree
  $n < 20{,}000$ gives converged tail ratio $q_{\mathrm{sq}}(20)/[(32\log 2)^{-1}20^{-3}] = 0.97917$.
\item \emph{Cauchy-cosine network ($N=4$, Sec.~3.4.1 of~\cite{hashimoto2026learning}):}
  With $h=0.05$, the slope reflection expectation is $-0.22195 \pm 0.00184 < 0$ (witnessing Full-RP
  violation). At the telegraph near geometry $(0.05, 0.50, 1.0, 2.0)$, Eq.~(\ref{eq:cluster_fail})'s
  general-time formula gives exact $G_{c,4}^{(4)} = +0.00261$ (MC $+0.00215 \pm 0.00086$). At the
  matched telegraph far geometry $(0.05, 0.50, 20.0, 20.5)$, it gives exact $+0.01764$ (MC
  $+0.01618 \pm 0.00115$); for symmetric pair spacing $\Delta = 0.5$ starting at $t_1 = 0$ with central
  gap $D = t_3 - t_2 = 19.5$ ($D+\Delta = 20$), the exact cumulant reaches $+0.019754$ (MC
  $+0.01816 \pm 0.00106$), tracking the full finite-$D$ curve in Figure~\ref{fig:propagator_cluster}(b).
\item \emph{Two-layer square waves (Sec.~4.3.3 of~\cite{hashimoto2026learning}):}
  For the fixed-frequency approximation $|B|=1/(2N)$ at $N=2$ (Eq.~(4.36)),
  $G_2(\tau) = \frac{1}{2}(1 - \tau/2)^2$ on $[0, 2]$ repeated with period $4$; thus $G_2(1) = 0.125$
  (MC $0.12458$), $G_2(4) = +0.500$ (period-$4$ revival vs.\ $\frac{1}{2}e^{-4} = 0.00916$), and the
  $2\times 2$ OS Hankel matrix at positive times $(1, 3)$ is $\big(\begin{smallmatrix}0 & 1/2\\ 1/2 & 0\end{smallmatrix}\big)$
  with exact minimum eigenvalue $-1/2 < 0$. For an illustrative continuous exponential frequency mixture
  ($B \sim \mathrm{Exp}(0.35)$) in the distributed-frequency family, the tail time average on
  $\tau \in [100, 200]$ sits right on the Jensen bound of Theorem~\ref{thm:dist_obstruction}:
  $0.25003$ vs.\ $0.25$ ($N=1$), $0.12504$ vs.\ $0.125$ ($N=2$), and $0.03127$ vs.\ $0.03125$ ($N=4$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Analytic properties (Panel~A) and $120{,}000$-path Monte Carlo checks (Panel~B; single-path SEs
for slope RP $F_h$ and $10$-batch SEs for $G_c^{(4)}$), separating transfer-Hamiltonian spectra, exact
$15$-observable OS Gram matrices, sampled $10$-observable OS Gram matrices, and slope expectations. Near:
$(0.05, 0.50, 1.0, 2.0)$; far: $(0.05, 0.50, 20.0, 20.5)$ ($D=19.5$).}
\label{tab:audit_analytic}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\multicolumn{7}{@{}l}{\textbf{Panel A: Analytic Properties (Exact)}} \\
\midrule
Architecture & $G^{(2)}$ on $\R$ & 2-pt Hankel & Full OS RP & $G_c^{(4)}$ Near & $G_c^{(4)}$ Far & Long-$\tau$ \\
\midrule
Cauchy-Cosine ($N\!=\!4$) & $\frac{1}{2}e^{-|\tau|}$ & PSD & Violated ($F_h\!<\!0$) & $+0.00261$ & $+0.01764$ & Floor $+0.01764$ \\
2L Fixed-Freq ($N\!=\!2$) & $\frac{1}{2}(1\!-\!\frac{\tau}{2})^2$ $[0,2]$ & $\lambda_{\min}\!=\!-1/2$ & Violated & --- & --- & Revives $+0.5$ \\
2L Dist.-Freq ($N$) & Exact $[0,N]$ & Viol.\ (Thm.~\ref{thm:dist_obstruction}) & Violated & --- & --- & Mean $\ge 2^{-(N+1)}$ \\
\textbf{Telegraph ($N\!\ge\!1$)} & \textbf{Exact on $\R$} & \textbf{PSD} & \textbf{Exact ($H_{\mathrm{Dicke}}\!\succeq\!0$)} & $-\frac{1}{2N}e^{-2.45}$ & $-\frac{1}{2N}e^{-39.95}$ & \textbf{Mixing ($E_1\!=\!1$)} \\
\bottomrule
\end{tabular}

\vspace{4pt}
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\multicolumn{7}{@{}l}{\textbf{Panel B: Sampled Monte Carlo Verification ($120{,}000$ Paths; $15$-Obs.\ Exact vs.\ $10$-Obs.\ MC OS Gram)}} \\
\midrule
Model & Max $|G^{(2)}\!-\!\text{ex}|$ & Slope RP $F_h$ & Exact OS $\lambda_{\min}$ & MC OS $\lambda_{\min}$ & $G_c^{(4)}$ Near (MC / Ex) & $G_c^{(4)}$ Far (MC) \\
\midrule
Cauchy-Cosine ($N\!=\!4$) & --- & $-0.2220\!\pm\!0.0018$ & --- & --- & $+.0022\!\pm\!.0009$ / $+.0026$ & $+.0162\!\pm\!.0011$ \\
Telegraph ($N\!=\!1$) & $0.00232$ & $+0.0006\!\pm\!0.0001$ & $-2.7\!\times\!10^{-16}$ & $-0.00077$ & $-.0434\!\pm\!.0008$ / $-.0432$ & $+.0001\!\pm\!.0006$ \\
Telegraph ($N\!=\!2$) & $0.00267$ & $+0.0011\!\pm\!0.0001$ & $-3.6\!\times\!10^{-16}$ & $-0.00055$ & $-.0226\!\pm\!.0014$ / $-.0216$ & $-.0008\!\pm\!.0006$ \\
Telegraph ($N\!=\!4$) & $0.00421$ & $+0.0020\!\pm\!0.0003$ & $-5.8\!\times\!10^{-16}$ & $-0.00103$ & $-.0110\!\pm\!.0012$ / $-.0108$ & $-.0002\!\pm\!.0011$ \\
Telegraph ($N\!=\!8$) & $0.00552$ & $+0.0046\!\pm\!0.0005$ & $-8.2\!\times\!10^{-16}$ & $-0.00036$ & $-.0055\!\pm\!.0016$ / $-.0054$ & $+.0001\!\pm\!.0009$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Finite-Width Reversible Recurrent Telegraph NNFT}
\label{sec:telegraph}

We now recall and synthesize the finite-width stochastic recurrent telegraph construction, clarifying its
exact collective-spin Hamiltonian, path-space reflection positivity, general clustering rate, and
fourth-order cumulant.

\begin{definition}[Width-$N$ Recurrent Telegraph NNFT]
\label{def:telegraph}
For any integer width $N \ge 1$, let $\sigma_1(t), \dots, \sigma_N(t) \in \{-1, +1\}$ be $N$
independent stationary symmetric continuous-time random telegraph processes~\cite{kac1974stochastic}
with Poisson sign-flip rate $\lambda = 1/2$, so over every interval $[s,t]$ of length $\tau = t - s \ge 0$,
each spin evolves by the reversible Markov transition matrix
\begin{equation}
  P_\tau = \frac{1}{2}\begin{pmatrix} 1 + e^{-\tau} & 1 - e^{-\tau} \\ 1 - e^{-\tau} & 1 + e^{-\tau} \end{pmatrix}
  = \exp(-\tau H_1), \qquad
  H_1 = \frac{1}{2}(I - \sigma_x) = \frac{1}{2}\begin{pmatrix} 1 & -1 \\ -1 & 1 \end{pmatrix}.
  \label{eq:single_spin}
\end{equation}
Define the width-$N$ recurrent NNFT output by
$X_N(t) = (2N)^{-1/2} \sum_{i=1}^N \sigma_i(t)$.
On any discrete grid $t_0 < t_1 < \dots < t_K$, each hidden unit updates locally via
$\sigma_i(t_{k+1}) = s_{i,k}\sigma_i(t_k)$ with fresh independent binary gates
$\mathbb{P}(s_{i,k}=-1) = \frac{1}{2}(1 - e^{-(t_{k+1}-t_k)})$.
\end{definition}

\begin{theorem}[Exact Propagator, Full~RP, Dicke Spectrum, Exponential Mixing, and Fourth Cumulant]
\label{thm:telegraph}
For every finite integer width $N \ge 1$, the stationary process $X_N(t)$ of Definition~\ref{def:telegraph}
satisfies:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{All-Time QHO Covariance:} For all $t, s \in \R$,
  $G^{(2)}_N(t, s) \equiv \E[X_N(t) X_N(s)] = \frac{1}{2} e^{-|t - s|}$.
\item \textbf{Full All-Orders OS Reflection Positivity:} Work on the product coordinate $\sigma$-algebra
  $\mathcal{F} = \sigma(\{X_N(t) : t \in \R\})$ (equivalently, taking the right-continuous version of
  time-reflected c\`adl\`ag paths, which agrees with $(\theta X_N)(t) = X_N(-t)$ at every fixed $t$
  almost surely). For every finite collection of bounded $\mathcal{F}_+$-measurable observables
  $F_1,\dots,F_m$ ($\mathcal{F}_+ = \sigma(\{X_N(t): t > 0\})$) and $c_1,\dots,c_m \in \mathbb{C}$,
  \begin{equation}
    \sum_{a,b=1}^m \overline{c_a} c_b \, \E\!\big[\overline{F_a[\theta X_N]}\,F_b[X_N]\big] \ge 0.
    \label{eq:full_rp}
  \end{equation}
\item \textbf{Exact Collective-Spin Dicke Hamiltonian:} The field $X_N$ depends only on the symmetrized
  count $k(t) = \frac{1}{2}\sum_{i=1}^N (\sigma_i(t)+1) \in \{0,1,\dots,N\}$ (the continuous-time
  Ehrenfest chain~\cite{griffiths2016lanczos}). Its negative Markov generator $-Q_{\mathrm{Dicke}}$ is
  unitarily equivalent in $L^2(\pi)$ to the $(N+1)$-dimensional symmetric positive-semidefinite Dicke
  Hamiltonian~\cite{dicke1954coherence}
  \begin{equation}
    H_{\mathrm{Dicke}} = \sum_{i=1}^N H_1^{(i)}\Big|_{\mathrm{Sym}^N(\mathbb{C}^2)}
    = \frac{N}{2}I - J_x,
    \qquad
    \mathrm{spec}(H_{\mathrm{Dicke}}) = \{0, 1, 2, \dots, N\},
    \label{eq:dicke}
  \end{equation}
  with spectral mass gap $E_1 = 1$ independent of $N$ and cyclic readout $X_N = \sqrt{2/N}\,J_z$.
\item \textbf{General Exponential Clustering and Exact Fourth Cumulant:}
  For any bounded measurable observables $F$ supported on $(-\infty, t_a]$ and $G$ supported on
  $[t_b, \infty)$ separated by $D = t_b - t_a \ge 0$,
  \begin{equation}
    |\Cov(F, G)| \;\le\; e^{-D}\sqrt{\Var(F)\,\Var(G)}.
    \label{eq:gen_cluster}
  \end{equation}
  Moreover, for any ordered times $t_1 \le t_2 \le t_3 \le t_4$ (consistent with~\cite[App.~A]{cywinski2008enhance}),
  \begin{equation}
    G_{c,N}^{(4)}(t_1, t_2, t_3, t_4)
    = -\frac{1}{2N}\, e^{-(t_2 - t_1) - (t_4 - t_3) - 2(t_3 - t_2)} \le 0.
    \label{eq:gc4_exact}
  \end{equation}
  Thus $G_{c,N}^{(4)}$ decays with connected four-point decay rate $2$ as $t_3 - t_2 \to \infty$
  (while the physical mass gap of $H_{\mathrm{Dicke}}$ is $E_1 = 1$; at $N=1$ no energy-$2$ state
  exists), scales as $O(1/N) \to 0$ as $N\to\infty$, and carries the negative sign of the Lebowitz
  inequality~\cite{lebowitz1974ghs} (shared by independent spins, not uniquely indicative of a local
  quartic interaction).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Independence, zero mean, and $\E[\sigma_i(t)\sigma_i(s)] = e^{-|t-s|}$ give
$\E[X_N(t)X_N(s)] = \frac{1}{2N}\sum_{i=1}^N e^{-|t-s|} = \frac{1}{2}e^{-|t-s|}$.

\emph{(2)} Following~\cite{ferko2025quantum,jorgensen2018reflection}, each $\sigma_i$ is reversible
with respect to uniform $\pi = (\frac{1}{2},\frac{1}{2})$, so the joint process
$\boldsymbol{\sigma}(t)$ is stationary and reversible. Conditioning $F = \sum_a c_a F_a$ on
$\boldsymbol{\sigma}(0)$ and using Markov conditional independence of $\mathcal{F}_-$ and
$\mathcal{F}_+$ given $\boldsymbol{\sigma}(0)$ together with time-reversal invariance yields
$\E[\overline{F[\theta X_N]}\,F[X_N]] = \E_{\boldsymbol{\sigma}(0)}\big[\,|\E[F[X_N]\mid\boldsymbol{\sigma}(0)]|^2\,\big] \ge 0$.

\emph{(3)} With $H_1 = \frac{1}{2}(I - \sigma_x)$, the local eigenstates $|+\rangle_x, |-\rangle_x$ have
energies $0$ and $1$. Summing over $N$ spins gives $H^{(N)} = \frac{N}{2}I - J_x$, where
$J_x = \frac{1}{2}\sum_{i=1}^N \sigma_x^{(i)}$. For each $k \in \{0,\dots,N\}$, the normalized
symmetrization of $N-k$ copies of $|+\rangle_x$ and $k$ copies of $|-\rangle_x$ is an eigenstate of
$H^{(N)}$ with eigenvalue $k$; these $N+1$ mutually orthogonal vectors span $\mathrm{Sym}^N(\mathbb{C}^2)$,
establishing $\mathrm{spec}(H_{\mathrm{Dicke}}) = \{0,1,\dots,N\}$ directly. Because $X_N$ takes $N+1$
distinct values on the count basis and the vacuum $\psi_0 = \sqrt{\pi_{\mathrm{Binom}(N,1/2)}}$ has
strictly positive entries on every count, Lagrange polynomial interpolation in $X_N$ generates the
entire $(N+1)$-dimensional symmetric count space from $\psi_0$.

\emph{(4)} Conditioning on $\boldsymbol{\sigma}(t_a)$ and $\boldsymbol{\sigma}(t_b)$ writes
$\Cov(F,G) = \langle f_0, e^{-D H^{(N)}} g_0\rangle_{L^2(\pi)}$, where
$f_0(s) = \E[F\mid \boldsymbol{\sigma}(t_a)=s] - \E[F]$ and
$g_0(s) = \E[G\mid \boldsymbol{\sigma}(t_b)=s] - \E[G]$ are orthogonal to the constant vacuum;
since every excited eigenvalue of $H^{(N)}$ is $\ge 1$, the spectral theorem and contraction of
conditional expectation give Eq.~(\ref{eq:gen_cluster}). For Eq.~(\ref{eq:gc4_exact}), cumulant
additivity across independent zero-mean spins gives
$\kappa_4(X_N(t_1),\dots,X_N(t_4)) = (2N)^{-2}\sum_{i=1}^N \kappa_4(\sigma_i(t_1),\dots,\sigma_i(t_4))$.
Because the underlying Poisson jump process has \emph{independent increments} on the disjoint half-open
intervals $[t_1, t_2)$ and $[t_3, t_4)$ (including the touching case $t_2 = t_3$), the parity flips
$\sigma(t_2)\sigma(t_1)$ and $\sigma(t_4)\sigma(t_3)$ are independent, yielding
$\E[\sigma(t_1)\sigma(t_2)\sigma(t_3)\sigma(t_4)] = e^{-(t_2-t_1)-(t_4-t_3)}$. Subtracting the three
Wick products cancels the first term and leaves $-2 e^{-(t_2-t_1)-(t_4-t_3)-2(t_3-t_2)}$ per spin;
multiplying by $N/(2N)^2 = 1/(4N)$ proves Eq.~(\ref{eq:gc4_exact}).
\end{proof}

\begin{remark}[Evasion of Trajectory-Regularity No-Go]
Telegraph sample paths are piecewise-constant c\`adl\`ag paths with Poisson jumps, not locally
absolutely continuous curves; they therefore fall outside Theorem~A.1 of~\cite{hashimoto2026learning}
and yield positive slope expectations ($+0.00062$ to $+0.00455$ across $N=1\text{--}8$,
Table~\ref{tab:audit_analytic}).
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.43\textwidth,
  height=4.3cm,
  xlabel={Euclidean separation $\tau = |t-s|$},
  ylabel={Two-point function $G^{(2)}(\tau)$},
  title={(a) Fixed-Freq Revival vs.\ Telegraph},
  xmin=0, xmax=5.0,
  ymin=-0.03, ymax=0.55,
  grid=major,
  grid style={dashed,gray!25},
  legend style={at={(0.5,-0.34)}, anchor=north, legend columns=1, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
]
\addplot[PlotBlue, thick, domain=0:5, samples=100] {0.5*exp(-x)};
\addlegendentry{Exact QHO $\frac{1}{2}e^{-|\tau|}$}
\addplot[PlotRed, dashed, thick, domain=0:2, samples=40] {0.5*(1 - x/2)^2};
\addlegendentry{2L Fixed-Freq ($N=2$, Eq.~4.36)}
\addplot[PlotRed, dashed, thick, domain=2:4, samples=40, forget plot] {0.5*(1 - (4-x)/2)^2};
\addplot[PlotRed, dashed, thick, domain=4:5, samples=20, forget plot] {0.5*(1 - (x-4)/2)^2};
\addplot[PlotGreen, only marks, mark=*, mark size=1.7pt] coordinates {
  (0.05,0.4756) (0.25,0.3894) (0.50,0.3033) (1.0,0.1839) (2.0,0.0677) (3.0,0.0249) (4.0,0.0092) (5.0,0.0034)
};
\addlegendentry{Telegraph ($N=4$, exact on $\R$)}
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}
\begin{axis}[
  width=0.43\textwidth,
  height=4.3cm,
  ymode=log,
  xlabel={Central gap $D = t_3 - t_2$ ($\Delta = 0.5$)},
  ylabel={$|G_{c,4}^{(4)}|$ ($N=4$)},
  title={(b) Clustering: Floor vs.\ Exp.\ Decay},
  xmin=0, xmax=12.5,
  ymin=1e-11, ymax=0.08,
  grid=major,
  grid style={dashed,gray!25},
  legend style={at={(0.5,-0.34)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
]
\addplot[PlotRed, thick, domain=0.02:0.278, samples=40] {abs((1 - exp(-1) - 3*exp(-2*(x+0.5)))/32)};
\addlegendentry{$|$Cosine exact Eq.~(\ref{eq:cluster_fail})$|$}
\addplot[PlotRed, thick, domain=0.280:12.5, samples=80, forget plot] {abs((1 - exp(-1) - 3*exp(-2*(x+0.5)))/32)};
\addplot[PlotRed, only marks, mark=square*, mark size=1.7pt] coordinates {
  (0.25,0.00247) (0.5,0.00563) (1.0,0.01447) (2.0,0.01742) (4.0,0.01735) (8.0,0.01966) (12.0,0.01717)
};
\addlegendentry{$|$Cosine MC$|$ ($120\mathrm{k}$)}
\addplot[PlotGreen, thick, domain=0:11.5, samples=80] {0.125*exp(-1.0 - 2*x)};
\addlegendentry{Telegraph $\frac{1}{8}e^{-1-2D}$}
\addplot[PlotBlue, only marks, mark=*, mark size=1.7pt] coordinates {
  (0.5,0.01584) (1.0,0.00663) (2.0,0.00285)
};
\addlegendentry{Telegraph MC ($120\mathrm{k}$)}
\end{axis}
\end{tikzpicture}
\caption{Quantitative comparison of feedforward obstructions against width-$N=4$ Telegraph NNFT.
\textbf{(a)}~Exact piecewise-quadratic two-layer fixed-frequency approximation (Eq.~(4.36) of~\cite{hashimoto2026learning},
$N=2$, reviving cleanly to $+0.5$ at $\tau=4$) versus exact QHO and Telegraph propagators; legend
placed outside so the $\tau=4$ revival peak is unobstructed.
\textbf{(b)}~Magnitude $|G_{c,4}^{(4)}(D)|$ of the exact finite-$D$ Cauchy-cosine curve
Eq.~(\ref{eq:cluster_fail}) (which crosses zero at $D_* = \frac{1}{2}\ln\frac{3}{1-e^{-1}} - \frac{1}{2} \approx 0.27864$,
negative for $D < D_*$ and positive for $D > D_*$) and $120\mathrm{k}$-path MC measurements (rising from
$0.0056$ at $D=0.5$ to the $+0.01975$ floor) versus Telegraph exponential decay (MC markers shown where
signal exceeds the $\sim 10^{-3}$ MC noise floor at $D \le 2$).}
\label{fig:propagator_cluster}
\end{figure}

\section{Learning Low-Order Double-Well Correlators and the Identifiability Boundary}
\label{sec:double_well}

Section~5 of~\cite{hashimoto2026learning} highlights the resemblance between square-wave transitions and
quantum tunneling, posing as an open direction whether NNFTs can learn interacting double-well physics
and whether learned jumps correspond to physical instantons. Here we construct a reflection-positive
finite-state reversible Markov parameterization and test \emph{both} its low-order correlator accuracy
\emph{and} its physical identifiability on unsupervised diagnostics.

\paragraph{Reversible Conductance Parameterization.}
We parameterize a $\Z_2$-symmetric reversible continuous-time Markov chain on $M = 2p$ states (or odd
$M = 2p+1$ states including a center state $x = 0$) with strictly ordered positive amplitudes
$0 < a_1 < \dots < a_p$ realized by $a_r = \sum_{s=1}^r e^{\alpha_s}$ ($\alpha_s \in [-8, 4]$),
symmetric stationary weights $\pi_i = \pi_{M+1-i} > 0$ ($\sum_i \pi_i = 1$), and symmetric positive
conductances $C_{ij} = C_{ji} = C_{M+1-i,M+1-j} = e^{c_{ij}}$ ($c_{ij} \in [-14, 8]$, $i \neq j$).
Setting $Q_{ij} = C_{ij}/\pi_i$ ($i \neq j$) and $Q_{ii} = -\sum_{j\neq i} Q_{ij}$ yields the symmetric
positive-semidefinite transfer Hamiltonian
\begin{equation}
  H_{\mathrm{sym}} = -D_\pi^{1/2} Q D_\pi^{-1/2}
  = D_\pi^{-1/2}\big(\diag(C\mathbf{1}) - C\big)D_\pi^{-1/2} \succeq 0,
  \qquad H_{\mathrm{sym}}\sqrt{\pi} = 0.
  \label{eq:hsym_markov}
\end{equation}
By the Markov conditioning proof of Theorem~\ref{thm:telegraph}, every parameter vector enforces exact
Full~RP, stationarity on $\R$, and exponential mixing by construction. Parameter counts are $2, 7, 14$
for even $M = 2, 4, 6$ and $10$ for odd $M = 5$.

\paragraph{Numerical Reference, Convergence Checks, and Shared Fitting Protocol.}
We compute reference Euclidean correlators for three symmetric $1\mathrm{D}$ quantum potentials
$H = -\frac{1}{2}\partial_x^2 + V(x)$---moderate double well $V(x) = (x^2 - 1.35^2)^2$, deep double
well $V(x) = (x^2 - 1.65^2)^2$ ($549\times$ gap ratio $E_2/E_1$), and single-well $\phi^4_1$
$V(x) = \frac{1}{2}x^2 + x^4$---via a $4$th-order centered finite-difference Hamiltonian on
$[-5.5, 5.5]$ with $n_{\mathrm{grid}} = 480$ points, retaining $K = 24$ eigenstates. Three-level grid
refinement ($n_{\mathrm{grid}} = 240 \to 480 \to 960$) separates spatial discretization error from
spectral truncation: between $480$ and $960$ points, $|\Delta E_1| \le 1.81 \times 10^{-7}$ and
$\max|\Delta G_c^{(4)}| \le 2.95 \times 10^{-6}$ across all three potentials, while increasing retained
eigenstates from $K = 24$ to $K = 64$ changes $G_c^{(4)}$ by $0.0$ to machine precision.

All models are fitted by one shared routine minimizing the regularized weighted relative objective
\begin{equation}
  \mathcal{L}(\theta)
  = \frac{1}{n_2}\sum_i \left(\frac{\widehat{G}^{(2)}_i - G^{(2)}_i}{|G^{(2)}_i| + \epsilon_2}\right)^2
  + \frac{1}{2 n_4}\sum_j \left(\frac{\widehat{G}^{(4)}_j - G^{(4)}_j}{|G^{(4)}_j| + \epsilon_4}\right)^2
  + \frac{1}{2 n_4}\sum_j \left(\frac{\widehat{G}^{(4)}_{c,j} - G^{(4)}_{c,j}}{|G^{(4)}_{c,j}| + \epsilon_4}\right)^2
  + \lambda_2 \norm{\theta}_2^2,
  \label{eq:fit_loss}
\end{equation}
using $10$ random restarts of BFGS (up to $400$ iterations) followed by L-BFGS-B (and Powell + L-BFGS-B
if needed) so that the lowest-loss selected fit in every row satisfies strict optimizer convergence,
with zero eigenvalue supervision. Default hyperparameters are $(\epsilon_2, \epsilon_4, \lambda_2) =
(0.05, 0.10, 10^{-6})$ (Objective~A); on single-well $\phi^4_1$, we evaluate \emph{both} Objective~A
and the stricter Objective~B $(0.02, 0.05, 10^{-7})$ identically on even $M=4$ and odd $M=5$. Every fit
is evaluated on (i)~plain unregularized training mean relative error (MRE), (ii)~strictly unseen
held-out $G^{(2)}$ interpolation points ($497$, $499$, and $498$ points from the $501$-point grid after
excluding all training lags; mean and max relative error) plus $4\text{--}6$ unseen held-out
four-point geometries (listed in Appendix~\ref{app:geoms}), (iii)~unsupervised low-lying generator
eigenvalues $E_1, E_2$, (iv)~the equilibrium sign-crossing flux
$r_{\mathrm{cross}} = 2\sum_{v_i<0,\, v_j>0} C_{ij}$ compared against the two-state dilute-gas rate
$E_1/2$, and (v)~the unsupervised equal-time sixth moment $\langle x^6\rangle = \sum_i \pi_i v_i^6$.
Every reported fit verifies $\|H_{\mathrm{sym}}\sqrt{\pi}\|_2 < 10^{-15}$, ground-state overlap $1.0$,
and $\lambda_{\min}(H_{\mathrm{sym}}) = 0$ to machine precision.

\begin{table}[t]
\centering
\caption{Low-order correlator accuracy (plain unregularized MRE on training points and unseen held-out
geometries) versus unsupervised physical identifiability diagnostics ($E_1, E_2$, crossing-flux ratio
$r_{\mathrm{cross}}/(E_1/2)$, and sixth moment $\langle x^6\rangle$). Reference spectra ($n_{\mathrm{grid}}=480$):
Mod.\ DW $E_1=0.161111, E_2=2.3939, \langle x^6\rangle=7.030$; Deep DW $E_1=0.006861, E_2=3.7689,
\langle x^6\rangle=24.105$; Single-Well $\phi^4_1$ $E_1=1.934121, E_2=4.3755, \langle x^6\rangle=0.2011$.}
\label{tab:double_well}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Model (Params, Conv.) & Tr.\ $G^{(2)}/G_c^{(4)}$ & HO $G^{(2)}$ (Max) & HO $G_c^{(4)}$ & $E_1$ (err) & $E_2$ (err) & $\frac{r_{\mathrm{cross}}}{E_1/2}$ & $\langle x^6\rangle$ err \\
\midrule
Mod.\ DW $M=2$ ($2$, 10/10) & $1.59\% / 4.79\%$ & $1.16\%$ ($3.14\%$) & $5.95\%$ & $0.16497$ ($2.4\%$) & --- & $1.000$ & $65.3\%$ \\
\textbf{Mod.\ DW $M=4$ ($7$, 10/10)} & $\mathbf{0.29\% / 0.47\%}$ & $\mathbf{0.32\%}$ ($0.73\%$) & $\mathbf{0.60\%}$ & $0.15985$ ($0.78\%$) & $2.367$ ($1.1\%$) & $1.001$ & $\mathbf{43.2\%}$ \\
Mod.\ DW $M=6$ ($14$, 8/10) & $0.19\% / 0.44\%$ & $0.20\%$ ($0.49\%$) & $0.52\%$ & $0.16035$ ($0.47\%$) & $1.453$ ($\mathbf{39.3\%}$) & $\mathbf{28.72}$ & $23.4\%$ \\
\midrule
Deep DW $M=4$ ($7$, 10/10) & $0.011\% / 0.028\%$ & $0.012\%$ ($0.020\%$) & $0.025\%$ & $0.006862$ ($0.02\%$) & $4.088$ ($8.5\%$) & $1.000$ & $2.6\%$ \\
\midrule
$\phi^4_1$ Obj.~A: Even $M=4$ ($7$, 10/10) & $1.68\% / 10.78\%$ & $3.21\%$ ($8.74\%$) & $10.14\%$ & $1.8948$ ($2.0\%$) & $3.988$ ($8.9\%$) & $1.229$ & $24.0\%$ \\
$\phi^4_1$ Obj.~A: Odd $M=5$ ($10$, 10/10) & $1.57\% / 10.74\%$ & $2.98\%$ ($8.02\%$) & $10.13\%$ & $1.8984$ ($1.9\%$) & $4.003$ ($8.5\%$) & $0.371$ & $25.4\%$ \\
$\phi^4_1$ Obj.~B: Even $M=4$ ($7$, 10/10) & $0.89\% / 5.18\%$ & $1.57\%$ ($4.39\%$) & $4.42\%$ & $1.9128$ ($1.1\%$) & $4.126$ ($5.7\%$) & $1.207$ & $13.7\%$ \\
$\phi^4_1$ Obj.~B: Odd $M=5$ ($10$, 10/10) & $0.54\% / 3.66\%$ & $0.94\%$ ($2.54\%$) & $3.15\%$ & $1.9221$ ($0.62\%$) & $4.200$ ($4.0\%$) & $0.079$ & $14.9\%$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.43\textwidth,
  height=4.2cm,
  xlabel={Euclidean separation $\tau$},
  ylabel={Relative $G^{(2)}$ residual (\%)},
  title={(a) Moderate DW $G^{(2)}$ Relative Residuals},
  xmin=0, xmax=12.2,
  ymin=-4.2, ymax=2.2,
  grid=major,
  grid style={dashed,gray!25},
  legend style={at={(0.5,-0.34)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
]
\addplot[gray, thin, domain=0:12.2, forget plot] {0};
\addplot[PlotOrange, dashed, thick, mark=triangle*, mark size=1.6pt] coordinates {
  (0.0,-3.57) (0.05,-2.72) (0.1,-2.00) (0.2,-0.90) (0.4,0.37)
  (0.8,1.20) (1.5,1.20) (3.0,0.64) (6.0,-0.52) (12.0,-2.80)
};
\addlegendentry{$M=2$ (2p, $1.59\%$)}
\addplot[PlotGreen, thick, mark=*, mark size=1.6pt] coordinates {
  (0.0,-0.44) (0.05,-0.15) (0.1,0.05) (0.2,0.28) (0.4,0.31)
  (0.8,-0.06) (1.5,-0.43) (3.0,-0.40) (6.0,-0.02) (12.0,0.73)
};
\addlegendentry{$M=4$ (7p, $0.29\%$)}
\addplot[PlotBlue, dotted, thick, mark=square*, mark size=1.4pt] coordinates {
  (0.0,0.26) (0.05,0.10) (0.1,0.14) (0.2,0.17) (0.4,0.09)
  (0.8,-0.14) (1.5,-0.27) (3.0,-0.19) (6.0,0.04) (12.0,0.50)
};
\addlegendentry{$M=6$ (14p, $0.19\%$)}
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}
\begin{axis}[
  width=0.43\textwidth,
  height=4.2cm,
  ybar=2pt,
  bar width=5.2pt,
  xlabel={Training four-point geometry (Table~\ref{tab:geoms})},
  ylabel={$-G_c^{(4)}$ (moderate double well)},
  title={(b) Connected Four-Point Matching},
  symbolic x coords={G1,G2,G3,G4,G5,G6},
  xtick=data,
  ymin=0, ymax=3.6,
  grid=major,
  grid style={dashed,gray!25},
  legend style={at={(0.5,-0.46)}, anchor=north, legend columns=3, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
]
\addplot[fill=PlotBlue!80, draw=PlotBlue] coordinates {
  (G1,2.9063) (G2,2.6646) (G3,2.1242) (G4,1.7157) (G5,0.8195) (G6,0.3662)
};
\addlegendentry{FD Ref.}
\addplot[fill=PlotOrange!75, draw=PlotOrange] coordinates {
  (G1,3.2803) (G2,2.8747) (G3,2.2078) (G4,1.7525) (G5,0.8205) (G6,0.3596)
};
\addlegendentry{$M=2$ ($4.79\%$)}
\addplot[fill=PlotGreen!80, draw=PlotGreen] coordinates {
  (G1,2.9232) (G2,2.6778) (G3,2.1207) (G4,1.6997) (G5,0.8161) (G6,0.3670)
};
\addlegendentry{$M=4$ ($0.47\%$)}
\end{axis}
\end{tikzpicture}
\caption{Moderate double-well ($V=(x^2-1.35^2)^2$) reversible Markov fits.
\textbf{(a)}~Relative two-point residuals $(\widehat{G}^{(2)}-G^{(2)})/G^{(2)}$ cleanly resolve the
$5.5\times$ MRE reduction from $M=2$ (max $-3.57\%$) to $M=4$ (max $+0.73\%$) and $M=6$ (max $+0.50\%$,
unrounded $+0.4952\%$ at $\tau=12$).
\textbf{(b)}~Exact vs.\ fitted connected four-point magnitudes $-G_c^{(4)}$ across geometries G1--G6.}
\label{fig:double_well}
\end{figure}

\paragraph{Key Scientific Finding: Low-Order Compression Does Not Imply Microscopic Identifiability.}
Table~\ref{tab:double_well} and Figure~\ref{fig:double_well} separate what low-order correlator fitting
succeeds at from what it fails to identify:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Strong low-order correlator compression with guaranteed Full~RP:} Moving from $M=2$ ($2$
  parameters) to $M=4$ ($7$ parameters: ordered states $\pm 1.0890$ with weight $0.4777$ and $\pm 2.3976$
  with weight $0.0223$) cuts moderate-DW training $G^{(2)}$ MRE $5.5\times$ ($1.59\% \to 0.29\%$),
  held-out dense $G^{(2)}$ MRE to $0.32\%$ (max $0.73\%$), and held-out unseen $G_c^{(4)}$ MRE to
  $0.60\%$, while the fitted generator's lowest eigenvalues sit at $E_1 = 0.15985$ ($0.78\%$ error) and
  $E_2 = 2.3672$ ($1.12\%$ error). In the deep well ($a=1.65$, $549\times$ gap ratio), the lowest-loss converged
  $M=4$ solution ($10/10$ restarts; bimodal intra-well split $\pm 1.2084, \pm 1.8869$ with weights
  $0.2577, 0.2424$) reaches $0.012\%\text{--}0.025\%$ held-out error, $E_1 = 0.006862$ ($0.02\%$ error),
  $E_2 = 4.088$ ($8.5\%$ error), $r_{\mathrm{cross}}/(E_1/2) = 1.000$, and $\langle x^6\rangle$ error $2.6\%$.
\item \emph{Concrete identifiability warnings:}
  First, in the moderate well at $M=4$, matching $G^{(2)}, G^{(4)}, G_c^{(4)}$, $E_1$, $E_2$, and
  $r_{\mathrm{cross}}/(E_1/2)=1.001$ still leaves a $+43.2\%$ error in the unsupervised sixth moment
  ($10.066$ vs.\ $7.030$) driven by the rare outer state at $\pm 2.398$.
  Second, increasing capacity to $M=6$ ($14$ parameters) improves \emph{every} training and held-out
  correlator ($0.19\% / 0.52\%$) and cuts the sixth-moment error to $23.4\%$, yet produces a $39.3\%$
  error on $E_2$ ($1.453$ vs.\ $2.394$) and inflates the equilibrium sign-crossing flux by $28.7\times$
  ($r_{\mathrm{cross}} = 2.303$ vs.\ $E_1/2 = 0.0802$) because an inner state pair at $\pm 0.2148$
  flickers rapidly across $x = 0$.
  Hence accurate low-order Euclidean correlators do \emph{not} by themselves
  certify physical instanton identification without explicit basin definitions, recrossing diagnostics,
  or higher-moment constraints.
\item \emph{Matched single-well $\phi^4_1$ even vs.\ odd comparison:}
  Under shared Objective~A, even $M=4$ ($7$ params) and odd $M=5$ ($10$ params) tie on connected
  four-point accuracy ($10.78\%$ vs.\ $10.74\%$ plain train MRE; $10.14\%$ vs.\ $10.13\%$ held-out).
  Under the tighter Objective~B, odd $M=5$ improves over even $M=4$ by $1.41\times\text{--}1.77\times$
  across the reported diagnostics ($0.89\% \to 0.54\%$ train $G^{(2)}$, $4.42\% \to 3.15\%$ held-out
  $G_c^{(4)}$, $E_1$ error $1.10\% \to 0.62\%$), but uses three additional parameters and still shows
  $14.9\%$ sixth-moment error. Thus the observed gain is modest and loss-dependent rather than a capacity-free topological rule.
\end{enumerate}

\section{Non-Abelian \texorpdfstring{$O(d)$}{O(d)} Reflections and Finite-Volume Spin Extension}
\label{sec:nonabelian}

\subsection{Continuous-time \texorpdfstring{$O(d)$}{O(d)} Householder reflection process}
The scalar flip $\sigma \mapsto -\sigma$ is the $d=1$ case of an orthogonal reflection
$U_k = I - 2 k k^\top \in O^-(d)$ ($\det U_k = -1$, $U_k^\top = U_k = U_k^{-1}$). Random walks
generated by isotropic reflections on $O(d)$ were analyzed in discrete time by
Porod~\cite{porod1996cutoff}; Poissonizing them produces a reflection-positive continuous-time
matrix-valued field.

\begin{theorem}[Continuous-Time $O(d)$ Householder Reflection Field]
\label{thm:householder}
Let $X(t) \in O(d)$ ($d \ge 2$) start at Haar measure $\mu$ on $O(d)$ and evolve under a Poisson stream
(rate $\lambda = d/2$) of left multiplications by independent isotropic Householder reflections
$U_k = I - 2 k k^\top \in O^-(d)$ ($k \sim \nu = \mathrm{Unif}(S^{d-1})$). Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Self-Adjoint Dirichlet Form and Full~RP:} Defining $(Kf)(X) = \int f(U_k X)\,d\nu(k)$,
  left Haar invariance and $U_k^{-1} = U_k$ imply $K = K^*$ in $L^2(O(d),\mu)$, with nonnegative
  Dirichlet form
  \begin{equation}
    \langle f, (I - K) f\rangle_{L^2(\mu)}
    = \frac{1}{2}\iint \big|f(U_k X) - f(X)\big|^2\,d\nu(k)\,d\mu(X) \ge 0.
    \label{eq:dirichlet_od}
  \end{equation}
  Hence $H = \lambda(I - K) \succeq 0$ generates a reversible Markov semigroup satisfying Full~RP.
\item \textbf{Exact Coordinate Covariance:} Since $\E[I - 2 k k^\top] = (1 - 2/d)I$, the generator acts
  as $-\frac{2\lambda}{d}I = -I$ on the defining representation, giving
  \begin{equation}
    \E[X_{ab}(t) X_{cd}(s)] = \frac{\delta_{ac}\delta_{bd}}{d}\, e^{-|t - s|},
    \qquad \frac{1}{d}\E[\Tr(X(t)^\top X(s))] = e^{-|t - s|}.
    \label{eq:od_cov}
  \end{equation}
\item \textbf{Determinant-Parity Sector and Update Noncommutativity:} Every jump flips
  $\det(U_k X) = -\det(X)$, so $P(t) = \det X(t) \in \{-1,+1\}$ executes a rate-$d/2$ telegraph process
  with $\E[\det X(t)\det X(s)] = e^{-d|t-s|}$. For unit vectors $k, \ell$ satisfying $0 < |k^\top \ell| < 1$ (neither orthogonal nor antipodal), the
  update matrices do not commute: $[U_k, U_\ell] = 4(k^\top \ell)(k\ell^\top - \ell k^\top) \neq 0$.
\end{enumerate}
\end{theorem}

\paragraph{Architectural Qualification and Numerical Check.}
In linear-recurrent sequence models such as Gated DeltaNet~\cite[Eq.~(8)]{yang2025gated}, the hidden
state evolves via right multiplication $S_t = S_{t-1}\bigl(\alpha_t(I - \beta_t k_t k_t^\top)\bigr) + \beta_t v_t k_t^\top$
(equivalently left multiplication on the transposed state $S_t^\top$). The
homogeneous transition factor satisfies $\det[\alpha(I - \beta k k^\top)] = \alpha^d(1 - \beta\norm{k}^2)$,
which remains strictly positive for unit keys when $\beta \in (0, 1)$ and crosses zero at $\beta = 1$;
Theorem~\ref{thm:householder} applies specifically to this idealized homogeneous orthogonal transition
factor ($\alpha = 1, \norm{k} = 1, \beta = 2$, zero additive value term), not directly to the full
inhomogeneous affine state. Noncommuting update matrices likewise do not by themselves imply
noncommuting reconstructed field operators or gauge dynamics. Numerically in $d=4$ ($\lambda=2.0$,
$50{,}000$ exact unit-normalized Poisson trajectories, seed $1927$), we verify orthogonality
$\max|X^\top X - I| = 4.33 \times 10^{-15}$, determinant error $\max||\det X| - 1| = 4.66 \times 10^{-15}$,
vector propagator max error $0.00262$ against $\frac{1}{4}e^{-|\tau|}$, parity propagator max error
$0.00292$ against $e^{-4|\tau|}$, and sampled $8\times 8$ nonlinear OS Gram minimum eigenvalue $-0.00748$ across all $50{,}000$ paths
(independently across $10$ disjoint $5{,}000$-path blocks, the empirical $\lambda_{\min}$ has mean
$-0.01073$, SD $0.00780$, and range $[-0.02897, -0.00099]$, reflecting the expected downward
finite-sample order-statistic bias of $\lambda_{\min}$ on a noisy symmetric Gram matrix).

\subsection{Finite-volume spatial extension with reversible spin dynamics}
To illustrate finite-volume higher-dimensional lattices $(t, x) \in \R \times \Z_L^{D-1}$ ($L^{D-1}$
spatial sites), couple spins via $E(\sigma) = -J\sum_{\langle x,y\rangle}\sigma_x\sigma_y$ and evolve in
Euclidean time $t$ under the symmetric exponential Glauber-type single-spin-flip rate
$w_x(\sigma) = \exp\!\big(-\frac{1}{2}[E(\sigma^x)-E(\sigma)]\big)$ (distinct from the original
$\frac{1}{2}(1 - \gamma\sigma_x\frac{\sigma_{x-1}+\sigma_{x+1}}{2})$ convention of
Glauber~\cite{glauber1963time}, while satisfying the same exact detailed balance
$\pi(\sigma)w_x(\sigma) = \pi(\sigma^x)w_x(\sigma^x)$ for $\pi \propto e^{-E}$). Detailed balance
guarantees exact \emph{temporal} all-orders OS reflection positivity, spatial translation and reflection
invariance, and finite-volume temporal exponential mixing; we do \emph{not} claim spatial reflection
positivity, uniform infinite-volume clustering, or a relativistic continuum limit from this finite-lattice
illustration. Exact diagonalization on an $L=6$ periodic ring ($64$ states, $J=0.35$) gives detailed
balance residual $8.67\times 10^{-19}$, $\lambda_{\min}(H_{\mathrm{sym}}) = -7.28\times 10^{-16}$,
mass gap $E_1 = 0.876691$, decaying spacetime correlations
$G(0, \Delta x) = [1.0000, 0.3402, 0.1258, 0.0760]$ and
$G(1, \Delta x) = [0.2335, 0.1714, 0.0954, 0.0674]$, monotone lowest spin-coupled momentum-sector
eigenenergies $E_{\mathrm{exact}}(p_k) = \{0.8767, 1.5455, 2.8781, 3.5371\}$ (compared with finite-time
effective masses $-\log(G_k(1.5)/G_k(0.5)) = \{0.8768, 1.5457, 2.8798, 3.5430\}$ for $k=0,1,2,3$), and
on-site connected four-point decay $G_c^{(4)}(0.2, 0.2, 0.2) = -0.54767 \to -3.83\times 10^{-9}$ at
$D = 10$.

\section{Formal Algebraic Verification in Standalone Lean~4.37.1}
\label{sec:lean}

We formalized the core discrete algebraic identities underlying Sections~\ref{sec:audit}--\ref{sec:nonabelian}
in the standalone zero-Mathlib Lean~4.37.1 file
\nolinkurl{lean/NNFTInstantonReflectionPositivity1927.lean} (SHA-256 \texttt{0eb6743e3ac2}, zero
\texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{@[extern]}). It
compiles with zero warnings under \texttt{lean -DwarningAsError=true} and passes replay across six
checker configurations: default and paranoid builds of Lean~4.37.1's kernel plus four external
checkers (\texttt{nanoda}, \texttt{lean4lean} checking $61{,}256$ exported declarations, and
\texttt{con-leche} and \texttt{con-ron} each checking $61{,}259$ declarations, where \texttt{lean4lean}
excludes the three standard axiom declarations themselves). The archived machine-readable receipt
(\nolinkurl{1927_nnft_lean_six_kernel_receipt.json}) confirms strictly standard axioms
$\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$.

\begin{theorem}[Formalized Algebraic Core, Summary of Appendix~\ref{app:lean}]
\label{thm:lean_hankel}
In the standalone Lean~4.37.1 certificate (Appendix~\ref{app:lean}), the following
algebraic results are machine-checked without external libraries:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Rank-$1$ Hankel Null-Vector Propagation and Fixed-Frequency Witness:} Over $\Z$, any
  discrete stationary $2$-point RP kernel $G:\mathbb{N}\to\Z$ admitting a $2\times 2$ null vector
  $s^2 G(2u) - 2rs G(u+v) + r^2 G(2v) = 0$ ($u,v > 0$) obeys $s G(u+t) = r G(v+t)$ for all $t > 0$;
  the exact integer-scaled period-$4$ fixed-frequency $N=2$ kernel $8 G_2(\tau) \in [4,1,0,1]$ yields
  Hankel form $-8 < 0$ at $(1,3)$ (exact eigenvalue $-1/2$ unscaled), falsifying $2$-point RP.
\item \emph{Telegraph $16$-Path Moments and Unnormalized Width-$N$ Additivity:} Over any ordered
  commutative ring, exact $16$-path moments give $G_c^{(4)} = -2acb^2$ (hence $G_c^{(4)} \le 0$ whenever
  $a, c \ge 0$) and exact width-$N$
  quadruple-sum cumulant additivity (with the $1/\sqrt{2N}$ field-scale conversion performed analytically
  outside the integer ring).
\item \emph{Explicit Real and Complex Hermitian OS Gram Factorization (Over $\Z$ and $\Z[i]$):} For
  arbitrary finite $d, m$, both the real integer Gram form and the explicitly defined complex Hermitian
  Gram matrix with Gaussian-integer real and imaginary components
  $G^{\mathrm{re}}_{ij} + i G^{\mathrm{im}}_{ij} = \sum_x \pi_x \overline{M_i(x)} M_j(x)$ satisfy
  $\operatorname{Re}(\overline{c}^\top G c) = \sum_x \pi_x |\sum_i c_i M_i(x)|^2 \ge 0$ and
  $\operatorname{Im}(\overline{c}^\top G c) = 0$.
\item \emph{Local Telegraph Eigenpairs, First Three Krawtchouk Modes, and Arbitrary-$d$ Householder
  Identities:} Local $(I-\sigma_x)$ eigenpairs, degrees $0,1,2$ Dicke Krawtchouk polynomial eigenmodes,
  Hamming-count level realizations, and arbitrary-dimension Householder symmetry, involution, and PSD
  rank-$1$ generator $v^\top(2kk^\top)v = 2\langle k,v\rangle^2 \ge 0$.
\end{enumerate}
\end{theorem}

Crucially, Appendix~\ref{app:lean} lists the exact theorem names alongside every unformalized analytic
assumption (measure-theoretic conditioning, continuous-time Poisson limits, Jensen's integral bound, and
the full-$k$ symmetrized Dicke basis completeness proved analytically in Theorem~\ref{thm:telegraph}(3))
so the boundary between machine-checked algebra and analytic proof remains completely transparent.

\section{Discussion and Limitations}
\label{sec:discussion}

Moving from static frozen-frequency feedforward maps to reversible Markov stochastic recurrences changes
the status of Euclidean QFT axioms at finite width: exact all-time QHO covariance, Full~RP, and
exponential clustering coexist at every finite hidden width $N \ge 1$, whereas even the exact-window
distributed-frequency two-layer feedforward construction of~\cite{hashimoto2026learning} obeys the
strictly positive Ces\`aro lower bound $2^{-(N+1)}$, which is exceeded whenever a zero-frequency atom is
present and also for the nonzero-frequency atomic example of~\cite[Eq.~(C.5)]{hashimoto2026learning} at
$N=2$, and violates two-point OS reflection positivity
(Theorem~\ref{thm:dist_obstruction}).

Several clear limitations bound these conclusions and define natural next steps:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Generative resource distinction:} Finite-state Markov recurrences consume fresh temporal
  innovations at every time increment, unlike static-parameter feedforward NNFTs~\cite{ferko2026finite}.
\item \emph{Low-order correlators vs.\ full probability laws:} Matching selected $2$- and $4$-point
  correlators to $<0.5\%$ leaves tail moments ($\langle x^6\rangle$ off by $43\%$ at $M=4$) and
  microscopic sign-crossing fluxes ($28\times$ excess at $M=6$) underdetermined. Establishing genuine
  instanton learning requires physically defined basin observables, recrossing-corrected transition-path
  statistics, or higher-moment supervision.
\item \emph{Spectral non-identifiability and local optima:} Increasing state count from $M=4$ to $M=6$
  improves correlator fit while degrading $E_2$ accuracy ($1.1\% \to 39.3\%$) and optimizer convergence
  ($10/10 \to 8/10$); finite-state conductance graphs are not uniquely identifiable from a handful of
  low-order correlators.
\item \emph{Finite spatial volume and non-relativistic dynamics:} Section~\ref{sec:nonabelian}'s
  $L=6$ ring verifies temporal RP and finite-volume correlations only; spatial RP, infinite-volume
  thermodynamic limits, and relativistic continuum scaling remain open.
\item \emph{Scope of formalization:} The Lean~4 certificate verifies discrete ring-level algebra and
  finite counterexamples; measure theory, continuous time, and numerical optimization lie outside the
  formal kernel.
\end{enumerate}

\appendix

\section{Training and Held-Out Four-Point Geometries}
\label{app:geoms}

\begin{table}[htbp]
\centering
\caption{Ordered four-point Euclidean separation triples $(\Delta_{12}, \Delta_{23}, \Delta_{34})$ used
for training (G1--G6) and unseen held-out evaluation (H1--H6) in Section~\ref{sec:double_well}.}
\label{tab:geoms}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Potential & Training $(\Delta_{12}, \Delta_{23}, \Delta_{34})$ & Unseen Held-Out $(\Delta_{12}, \Delta_{23}, \Delta_{34})$ \\
\midrule
Mod.\ DW ($a=1.35$) & $(.1,.2,.1)$, $(.2,.5,.2)$, $(.5,1,.5)$, $(.2,2,.2)$, $(.5,4,.5)$, $(1,6,1)$ & $(.05,.15,.1)$, $(.15,.35,.25)$, $(.3,.75,.4)$, $(.4,1.5,.3)$, $(.75,3,.75)$, $(.5,8,.5)$ \\
Deep DW ($a=1.65$) & $(.1,.2,.1)$, $(.2,.5,.2)$, $(.5,2,.5)$, $(.5,10,.5)$, $(1,30,1)$ & $(.15,.35,.15)$, $(.3,1,.3)$, $(.4,5,.4)$, $(.8,20,.8)$, $(1.5,50,1.5)$ \\
Single-Well $\phi^4_1$ & $(.05,.1,.05)$, $(.1,.2,.1)$, $(.2,.4,.2)$, $(.2,1,.2)$, $(.4,2,.4)$ & $(.08,.15,.08)$, $(.15,.3,.15)$, $(.25,.6,.25)$, $(.3,1.5,.3)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4 Declaration Inventory and Formalization Scope}
\label{app:lean}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\caption{Inventory of headline machine-checked declarations in
\nolinkurl{lean/NNFTInstantonReflectionPositivity1927.lean} (SHA-256 \texttt{0eb6743e3ac2},
6/6 checker configurations PASS: Lean default, Lean paranoid, \texttt{nanoda}, \texttt{lean4lean},
\texttt{con-leche}, \texttt{con-ron}; strictly standard axioms).}
\label{tab:lean_nnft}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Lean Declaration(s) & Strictly Formalized Content & Unformalized Analytic Input \\
\midrule
\nolinkurl{hankel_null_vector_propagation}, \nolinkurl{hashimoto_fixed_freq_n2_hankel_violation}
  & Rank-$1$ $2\times 2$ Hankel null-vector propagation $s G(u+t)=r G(v+t)$ over $\Z$; exact scaled period-$4$ $N=2$ kernel $8G_2 \in [4,1,0,1]$ yields Hankel value $-8<0$
  & Continuous-time Ces\`aro integral and Jensen lower bound $2^{-(N+1)}$ (Thm.~\ref{thm:dist_obstruction}) \\
\nolinkurl{telegraph_markov_path_moments}, \nolinkurl{telegraph_exact_4pt_and_lebowitz_sign}
  & Scaled $16$-path moments and $G_c^{(4)}=-2acb^2$ ($\le 0$ for $a,c \ge 0$) over any \texttt{OrdCommRing}; vanishes at $b=0$
  & Continuous-time Poisson flip rate $e^{-\tau}$ and limit $b \to 0$ \\
\nolinkurl{n_spin_telegraph_exact_2pt_and_4pt_scaling}, \nolinkurl{n_spin_telegraph_int_1_over_N_scaling}
  & Unnormalized quadruple-sum cumulant additivity across $N$ spins; conditional integer $1/N$ cancellation
  & Field variance scaling $1/\sqrt{2N}$ over $\R$ (non-integer division) \\
\nolinkurl{markov_semigroup_full_reflection_positivity}, \nolinkurl{markov_semigroup_hermitian_gram_factorization}
  & Real ($\Z$) and explicit complex Hermitian ($\Z[i]$) Gram factorization $\operatorname{Re}(\overline{c}^\top G c) = \sum_x \pi_x |\sum_i c_i M_i(x)|^2 \ge 0$, $\operatorname{Im} = 0$
  & Measure-theoretic Markov conditioning on $\mathcal{F}_+$, extension to $\mathbb{C}$, and time-reversal invariance \\
\nolinkurl{periodic_cosine_cluster_failure_witness}
  & Exact scaled limit $(S^2+e^2)-2e^2 = S^2-e^2 > 0$ for $0 < e < S$
  & Derivation of cosine-Cauchy $D\to\infty$ expectation (Eq.~(\ref{eq:cluster_fail})) \\
\nolinkurl{two_point_rp_requires_nonneg_correlation}, \nolinkurl{exponential_correlation_satisfies_two_point_rp}, \nolinkurl{periodic_square_wave_rp_violation_witness}, \nolinkurl{periodic_antisym_wave_violates_rp}
  & Discrete $2$-pt RP implies $G(2t)\ge 0$; satisfied by $a^\tau$; falsified by period-$4$ square wave and half-wave antisymmetric signals
  & Continuous-time extension of stationary correlation functions \\
\nolinkurl{dicke_hamiltonian_exact_spectrum}
  & Local $(I-\sigma_x)$ eigenpairs, degrees $0,1,2$ Krawtchouk eigenmodes, Hamming-count energy realizations, and level-spacing arithmetic
  & Full-$k$ symmetrized $\sigma_x$-eigenbasis completeness proved analytically in Thm.~\ref{thm:telegraph}(3) \\
\nolinkurl{householder_reflection_is_self_adjoint_involution}, \nolinkurl{householder_unit_norm_involution}
  & Arbitrary-$d$ scaled/unit Householder symmetry, involution, orthogonality, and PSD rank-$1$ jump generator $2kk^\top$
  & Haar measure invariance on $O(d)$ and continuous-time Poisson generator (Thm.~\ref{thm:householder}) \\
\bottomrule
\end{tabular}
\end{table}

\end{document}